\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Sph}{\mathbb S^1}
\newcommand{\e}{\varepsilon}
\newcommand{\n}[1]{\|#1\|}
\newcommand{\jb}[1]{\langle #1\rangle}
\newcommand{\ls}{\lesssim}
\newcommand{\pe}{\perp}
\newcommand{\one}{\mathbf 1}
\newcommand{\Vlow}{V_{\mathrm{low}}}
\newcommand{\Vhigh}{V_{\mathrm{high}}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Rea}{Re}
\title[A radiation equation with phase feedback]{Global boundedness and strong convergence for a radiation equation with phase feedback}
\author{Zhisong He}
\address{Independent researcher. ORCID: 0009-0000-2225-2186}
\date{31 December 2026}
\begin{document}
\begin{abstract}
We study the equation $B'=e^{-i\theta}F(t)$, $\theta'=\beta\n{B}_{L^2}^2$, in which the source $F$ is a bilinear oscillatory integral of a datum $f\in L^2(\R^2\times\R)$. Without the feedback $\theta$, the general bound $\n{B(t)}\ls |t|^{1/4}\n f^2$ cannot be improved by any factor tending to zero, even for radial data. We prove that with feedback the solution is bounded for all time and converges strongly as $t\to\pm\infty$, provided that $f$ has more than $1/4$ of an angular derivative in $L^2$ in the two transverse variables. Radial data are included, and no regularity in the other variables, decay or frequency localization is assumed. The bound has the form $\sup_t\n{B(t)}\le C\beta^{-1/6}\n f_\sigma^{4/3}$, and both powers are dictated by scaling. For the opposite sign of the longitudinal dispersion there is no resonance, and we obtain the same for all $L^2$ data. The main step is a trilinear space-time estimate at a critical exponent, where the corresponding bilinear estimate fails even for radial data. When the two longitudinal frequencies are close, the usual bilinear gain disappears. We recover it by using orthogonality in time for the product of a free wave and the test wave before taking a supremum in the radius.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{The equation and the results}
Fix $p,\beta>0$ and $h\neq0$. We assume $h>0$ unless stated otherwise; this is the difficult sign, as Theorem~\ref{neg} shows. We write frequencies in $\R^3$ as $(\xi,r)$, where $\xi\in\R^2$ is the transverse and $r\in\R$ the longitudinal frequency. For $g,k\in L^2(\R^3)$ and $x=(x_\pe,x_3)\in\R^2\times\R$ set
\begin{equation}\label{source}
F_{g,k}(t,x)=\int g(\xi,r)\,k(\eta,s)\,e^{it[h(r^2+s^2)/2-|\xi-\eta|^2/(4p)]}\,d\xi\,dr,\qquad (\eta,s)=x-(\xi,r).
\end{equation}
Given $f\in L^2(\R^3)$, we consider
\begin{equation}\label{eq}
B'(t)=e^{-i\theta(t)}F_{f,f}(t),\qquad \theta'(t)=\beta\n{B(t)}^2,\qquad B(0)=0,\ \theta(0)=0,
\end{equation}
for $B(t)\in L^2(\R^3)$. Norms without subscript are $L^2$ norms. The equation arises as a formal model for the radiation emitted by two resonant wave packets in a three-field wave system \cite{HeI,HeII}. The quantity $\n B^2$ is the normalized radiated energy, and the phase $\theta$ records the slow detuning that this energy causes. Appendix~\ref{app} describes this origin and lists the hypotheses that remain unproved there. The theorems below concern \eqref{eq} itself.

The question is whether $\n{B(t)}$ can grow without bound. Strichartz estimates give $F_{f,f}\in L^{4/3}_tL^2_x$ (see \eqref{str}), so \eqref{eq}, understood in integrated form, has a unique global absolutely continuous solution $B:\R\to L^2(\R^3)$ for every $f\in L^2$, and
\begin{equation}\label{trivial}
\n{B(t)}\le C|t|^{1/4}\n f^2 .
\end{equation}
Our first observation is that \eqref{trivial} is sharp if the feedback is removed.

\begin{theorem}[No feedback]\label{nofb}
Let $\omega:[1,\infty)\to(0,\infty)$ be continuous with $\omega(t)\to0$ as $t\to\infty$. For all $f$ in a residual subset of the space of radial functions in $L^2(\R^2\times\R)$,
\[
\limsup_{t\to\infty}\ \frac{1}{\omega(t)\,t^{1/4}}\Big\|\int_0^tF_{f,f}(t')\,dt'\Big\|=\infty .
\]
In particular $\n B$ is unbounded for these data when $\beta=0$.
\end{theorem}

Here and below, \emph{radial} means that $f(\cdot,r)$ is radial on $\R^2$ for almost every $r$. To state the result with feedback, let $\varphi$ be the angular variable of $\xi$. For $\sigma\ge0$ and $f=\sum_{m\in\Z}f_m(|\xi|,r)e^{im\varphi}$ put
\[
\n f_\sigma^2=\sum_m\jb m^{2\sigma}\n{f_me^{im\varphi}}^2,\qquad \jb m=(1+m^2)^{1/2}.
\]
For radial $f$ this is $\n f$. For $\sigma\le1$ it is at most $\n f+\n{\,|\xi|\nabla_\xi f}$.

\begin{theorem}\label{main}
Let $\sigma>1/4$. There is a constant $C$ depending only on $p,h,\sigma$ such that, if $\n f_\sigma<\infty$, the solution of \eqref{eq} satisfies
\begin{equation}\label{bound}
\sup_{t\in\R}\n{B(t)}\le C\beta^{-1/6}\n f_\sigma^{4/3}.
\end{equation}
Moreover there are $B_\pm\in L^2(\R^3)$ with $B(t)\to B_\pm$ in $L^2$ as $t\to\pm\infty$.
\end{theorem}

The centre of the polar coordinates may be any point $\xi_0\in\R^2$, since a translation of $f$ in $\xi$ only translates $F_{f,f}$. The dependence of $f$ on $|\xi|$ and $r$ is arbitrary: the two may be coupled, and arbitrarily high frequencies and rough profiles are allowed. This is the point of the theorem. If $f$ is regular in \emph{all} variables, for instance $f\in H^s(\R^3)$ with $s>1/4$, then $F_{f,f}\in L^1_tL^2_x$ and $B$ is bounded and convergent for a trivial reason, even without feedback (Proposition~\ref{smooth}). Theorem~\ref{nofb} shows that this is no longer true if only angular regularity is assumed.

For $h<0$ the source has nonpositive time frequency, while $\theta'\ge0$. There is no resonance, and the feedback alone controls the solution for all data.

\begin{theorem}\label{neg}
Let $h<0$. For every $f\in L^2(\R^3)$ the solution of \eqref{eq} converges strongly in $L^2$ as $t\to\pm\infty$, and $\sup_t\n{B(t)}\le C\beta^{-1/6}\n f^{4/3}$ with $C$ depending only on $p,h$.
\end{theorem}

Theorem~\ref{nofb} and its proof hold for $h<0$ as well, so here too the boundedness is due to the feedback.

Both powers in \eqref{bound} are forced. If $(f,B,\theta)$ solves \eqref{eq}, then so does
\begin{equation}\label{scaling}
f_\mu(\xi,r)=\mu^{-3/4}f(\xi/\mu,r/\mu),\qquad B_\mu(t,x)=\mu^{-1/2}B(\mu^2t,x/\mu),\qquad\theta_\mu(t)=\theta(\mu^2t),
\end{equation}
and here $\n{f_\mu}_\sigma=\mu^{3/4}\n f_\sigma$, $\n{B_\mu(t)}=\mu\n{B(\mu^2t)}$. This gives the power $4/3$. Similarly, $B=\beta^{-1/2}\widetilde B$ and $f=\beta^{-1/4}\widetilde f$ reduce \eqref{eq} to the case $\beta=1$, which gives the power $-1/6$. In particular the bound degenerates as $\beta\to0$, in agreement with Theorem~\ref{nofb}.

The convergence in Theorem~\ref{main} has no rate that depends on the norm alone, see Proposition~\ref{norate}. For $h>0$ we do not know whether $\sup_t\n{B(t)}$ is finite for every $f\in L^2(\R^3)$.

\subsection{Idea of the proof}
The source oscillates in time with frequency $q=h(r^2+s^2)/2-|\xi-\eta|^2/(4p)$, and it resonates with the feedback only where $q=\theta'=\beta\n B^2$. Suppose that $\n B\ge a$. The part of the source with $|r|,|s|\le M$ has $q\le hM^2$, so it is not resonant if $hM^2$ is well below $\beta a^2$, and we can integrate by parts along the trajectory. This is done in Section~\ref{fb} and is fairly standard. It uses no angular regularity.

At high longitudinal frequency $\theta'$ may agree with $q$, and the feedback is of no help. We show instead that frequencies of size $K$ contribute only $O(K^{-1/2})$ to $B$, \emph{whatever} bounded scalar factor multiplies the source. By duality, and after writing the source as a product of free waves, this becomes the estimate
\begin{equation}\label{tri0}
\int_\R\Big|\int_{\R^3}U_gU_k\overline{V_H}\,dy\,dz\Big|dt\le CK^{-1/2}\n g_\sigma\n k_\sigma\n H .
\end{equation}
Here $U_g,U_k$ propagate in both the transverse and the longitudinal variables, and $V_H$ only in the transverse ones.

If the two longitudinal frequencies differ by at least $cK$, then \eqref{tri0} is easy. The product of the transverse $L^2$ norms of $U_g$ and $U_k$ lies in $L^2_{t,z}$ with norm $O(K^{-1/2})$, and $V_H$ is controlled by Tao's angularly averaged endpoint Strichartz estimate \cite{Tao}. The difficulty is the region where the two longitudinal frequencies are close. At distance $d$ the same argument gives $d^{-1/2}$, which is useless as $d\to0$, and the endpoint estimate has no room to compensate. We therefore localize to transverse frequency $\lambda$ and radius $R$ and look for a negative power of $R\lambda$. If $\lambda\gtrsim K$, cutting the longitudinal frequencies into intervals of a suitable length suffices (Lemma~\ref{I2}). If $\lambda\ll K$, this loses $(K/\lambda)^{1/4}$. The remedy is that the time frequency of $U_k\overline{V_H}$ is $hs^2/2+O(\lambda^2)$. Hence, if we cut $s$ into intervals of length $\lambda^2/K$, the corresponding products are almost orthogonal in time. Each piece now has longitudinal frequency width much smaller than $\lambda$, so its longitudinal dispersion is harmless. The orthogonality has to be used \emph{before} the supremum in the radius is taken, because the radius at which the supremum is attained depends on time and destroys the frequency support. This is Lemma~\ref{I1}, the core of the paper.

Passing from radial data to angular regularity costs little. For a single angular mode $m$ the localized estimates hold with a loss of one power of $\jb m$. A second set of estimates has no gain in $R\lambda$ but also no loss in $m$. Interpolating between them reduces the loss to $\jb m^{\theta}$ with $\theta$ as small as we like. The sum over modes is then controlled by $\int_{\Sph}abh\le\n a_{L^4}\n b_{L^4}\n h_{L^2}$ and the embedding $H^{1/4}(\Sph)\subset L^4(\Sph)$, and this is where the condition $\sigma>1/4$ comes from.

\subsection{Relation to known estimates}
Without the third wave, \eqref{tri0} would follow from an $L^1_tL^2_x$ bound for $U_gU_k$. In three space dimensions $(q,r)=(1,2)$ is a critical exponent for bilinear restriction. The theorem of Candy for general phases \cite[Theorem 1.2]{Candy} requires $1/q+2/r<2$ in this dimension, and the endline theorem of Yang for elliptic paraboloids \cite[Theorem 1.1]{Yang} excludes exactly this point. Moreover the phase $hr^2/2-|\xi|^2/(2p)$ is indefinite, a case in which bilinear estimates need additional separation conditions \cite{Lee,Vargas}. In fact, for our phase the $L^1_tL^2_x$ bound is false for longitudinal frequencies of size $K$, even for radial $g$ and $k$ (Proposition~\ref{fail}). The third wave is therefore needed, and what we use is that $H$ does not depend on time.

Decompositions into physical annuli for radial data go back at least to Shao \cite{Shao}, see also \cite{GuoWang}. Angular regularity as a substitute for radial symmetry in Strichartz estimates was studied by Cho and Lee \cite{ChoLee}, among others.

\subsection*{Notation}
$C$ denotes constants depending only on $p$ and $h$ (and $\sigma$ or $\theta$ where indicated), and $a\ls b$ means $a\le Cb$. By the reduction above we take $\beta=1$ from Section~\ref{tools} on, except in Appendix~\ref{app}. We write $\rho\sim R$ for $R\le\rho<2R$. Sums over $R,\gamma,\lambda,K$ are over dyadic values.

\section{The equation without feedback}
We use some standard facts from Section~3.1, which do not depend on this section. By \eqref{str} and H\"older's inequality, $T_t(g,k):=\int_0^tF_{g,k}(t')\,dt'$ satisfies $\n{T_t(g,k)}\ls|t|^{1/4}\n g\n k$.

\begin{proof}[Proof of Theorem~\ref{nofb}]
Let $X$ be the space of radial functions in $L^2(\R^3)$ and let $N(t)$ be the supremum of $\n{T_t(g,g)}$ over $g\in X$ with $\n g\le1$, which is finite. The scaling \eqref{scaling} gives $\n{T_t(g_\mu,g_\mu)}=\mu\n{T_{\mu^2t}(g,g)}$ and $\n{g_\mu}^2=\mu^{3/2}\n g^2$, so $N(t)=\mu^{-1/2}N(\mu^2t)$ for all $\mu>0$. Therefore
\[
N(t)=N(1)\,t^{1/4},\qquad t>0.
\]
Here $N(1)>0$, since for a nonnegative bump function $g\ne0$ we have $F_{g,g}(0)=g*g\neq0$ and hence $T_t(g,g)\ne0$ for small $t$.

Consider the closed sets $A_j=\{f\in X:\n{T_t(f,f)}\le j\,\omega(t)t^{1/4}\text{ for all }t\ge1\}$. If some $A_j$ contained a closed ball of radius $\e$ around $f_0$, then for $\n g\le\e$ the identity
\[
T_t(g,g)=\tfrac12\big[T_t(f_0+g,f_0+g)+T_t(f_0-g,f_0-g)\big]-T_t(f_0,f_0)
\]
would give $\n{T_t(g,g)}\le 2j\omega(t)t^{1/4}$, so $N(1)\le2j\e^{-2}\omega(t)$ for all $t\ge1$. This contradicts $\omega(t)\to0$. Hence $\bigcup_jA_j$ is meagre. For $f$ outside this union the quotient in the theorem is unbounded on $[1,\infty)$. It is bounded on compact subsets, so its upper limit at infinity is infinite. For the last statement take $\omega(t)=t^{-1/4}$.
\end{proof}

For data that are regular in all variables the situation is different. The next statement is elementary, and we include it to make clear what Theorem~\ref{main} adds. Let $\dot B^{1/4}_{2,1}(\R^3)$ be the homogeneous Besov space in the variables $(\xi,r)$, with norm $\sum_{j\in\Z}2^{j/4}\n{f_j}$, where the Fourier transform of $f_j$ is the restriction of that of $f$ to $2^j\le|Y|<2^{j+1}$.

\begin{proposition}\label{smooth}
$\n{F_{f,f}}_{L^1_tL^2_x}\ls\n f_{\dot B^{1/4}_{2,1}}^2$. In particular, if $f\in H^s(\R^3)$ for some $s>1/4$, then the solution of \eqref{eq} is bounded and converges in $L^2$ as $t\to\pm\infty$, for every $\beta\ge0$ and either sign of $h$.
\end{proposition}
\begin{proof}
Let $U_f$ be the free wave defined in Section~\ref{tools}. By \eqref{dual} it suffices to show $\n{U_f}_{L^2_tL^4}\ls\sum_j2^{j/4}\n{f_j}$. At $t=0$ the wave $U_{f_j}$ is supported in $|Y|\sim2^j$, so its $L^{4/3}$ norm is $O(2^{3j/4}\n{f_j})$, and the dispersive estimate gives $\n{U_{f_j}(t)}_{L^4}\ls|t|^{-3/4}2^{3j/4}\n{f_j}$. The $L^2_t$ norm of this over $|t|\ge2^{2j}$ is $O(2^{j/4}\n{f_j})$. For $|t|\le2^{2j}$ the Strichartz bound in $L^{8/3}_tL^4$ and H\"older's inequality give the same. Finally $\n{F_{f,f}}\in L^1_t$ implies the assertions on $B$, and $H^s\subset\dot B^{1/4}_{2,1}$ for $s>1/4$.
\end{proof}

\section{Tools}\label{tools}
\subsection{Free waves}
Let $(y,z)\in\R^2\times\R$ be dual to $(\xi,r)$ and set
\begin{align*}
U_g(t,y,z)&=\int g(\xi,r)\,e^{i(y\cdot\xi+zr)+it(hr^2/2-|\xi|^2/(2p))}\,d\xi\,dr,\\
V_H(t,y,z)&=\int H(x)\,e^{i(y\cdot x_\pe+zx_3)-it|x_\pe|^2/(4p)}\,dx .
\end{align*}
Since $\frac{|\xi|^2+|\eta|^2}{2p}=\frac{|\xi+\eta|^2}{4p}+\frac{|\xi-\eta|^2}{4p}$, the functions $F_{g,k}(t)$ and $U_gU_k(t)$ differ by a Fourier transform and a unimodular factor in the output variable. Thus, with constants $c,c'$,
\begin{equation}\label{dual}
\langle F_{g,k}(t),H\rangle=c\int U_gU_k\overline{V_H}\,dy\,dz,\qquad \n{F_{g,k}(t)}=c'\n{U_gU_k(t)} .
\end{equation}
The phase of $U_g$ is a nondegenerate quadratic form on $\R^3$, so $\n{U_g}_{L^{8/3}_tL^4}\ls\n g$ by the (non-endpoint) Strichartz estimate \cite{KT}. By H\"older's inequality
\begin{equation}\label{str}
\n{F_{g,k}}_{L^{4/3}_tL^2_x}\ls\n g\n k,\qquad g,k\in L^2(\R^3).
\end{equation}
This gives \eqref{trivial}, and the global solution of \eqref{eq} follows by Picard iteration.

We say that $g$ is \emph{a function of mode $m$} if $g=g_0(|\xi|,r)e^{im\varphi}$. Then $U_g(t,y,z)=e^{im\alpha}u(t,\rho,z)$ in polar coordinates $y=\rho e^{i\alpha}$, with
\begin{equation}\label{bessel}
u(t,\rho,z)=2\pi i^m\int\!\!\int g_0(\kappa,r)J_m(\rho\kappa)\,e^{izr+it(hr^2/2-\kappa^2/(2p))}\,\kappa\,d\kappa\,dr,
\end{equation}
and similarly for $V_H$. In particular $|U_g|$ depends only on $(t,\rho,z)$. If $g,k$ have modes $m,l$, then $F_{g,k}$ has mode $m+l$, and in \eqref{dual} only the component of $H$ of mode $m+l$ matters.

For any $H$ the function
\[
v_H(z)=\n{V_H(t,\cdot,z)}_{L^2_y},\qquad\n{v_H}_{L^2_z}\ls\n H,
\]
does not depend on $t$, because $V_H$ does not propagate in $z$. We use this repeatedly.

\subsection{Two longitudinal estimates}
\begin{lemma}\label{long}
\textup{(i)} If $g$ is supported in $|r|\ge K/2$, then $\sup_z\int\n{U_g(t,\cdot,z)}_{L^2_y}^2dt\ls K^{-1}\n g^2$.

\textup{(ii)} If the longitudinal supports of $g$ and $k$ are at distance at least $d$, then
\[
\Big\|\,\n{U_g(t,\cdot,z)}_{L^2_y}\n{U_k(t,\cdot,z)}_{L^2_y}\Big\|_{L^2_{t,z}}\ls d^{-1/2}\n g\n k .
\]
\end{lemma}
\begin{proof}
The transverse group is unitary and can be removed from the $L^2_y$ norms. For (i) use $hr^2/2$ as a variable on $r>0$ and on $r<0$, and apply Plancherel's theorem in $t$. The inverse Jacobian is $1/(h|r|)$. For (ii) the square of the left side is the integral of $|U_g(t,y,z)U_k(t,y',z)|^2$ over $(t,z,y,y')$, and since $y,y'$ are independent, both transverse groups can be removed. Now take $(r+s,h(r^2+s^2)/2)$ as variables. This map is at most two-to-one with Jacobian $h|r-s|\ge hd$, and Plancherel's theorem in $(t,z)$ gives the claim.
\end{proof}

\subsection{Transverse estimates without loss in the mode}
\begin{lemma}\label{trans}
The following hold with constants independent of the mode.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $u\in L^2(\R^2)$ is a function of a single mode with $\widehat u$ supported in $|\xi|\le\nu$, then $\sup_{|y|\ge R}|u|\ls(\nu/R)^{1/2}\n u$. For every $u$ with this frequency support, $\sup|u|\ls\nu\n u$.
\item If $k$ is supported in $\lambda\le|\xi|<2\lambda$, then $\displaystyle\int_{\R^2_{t,z}}\int_{|y|\le2R}|U_k|^2\,dy\,dt\,dz\ls\frac R\lambda\n k^2$.
\item If $H$ is a function of a single mode, then $\n{V_H}_{L^2_{t,z}L^\infty_y}\ls\n H$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), $|u|$ is radial, so $\rho|u(\rho)|^2\le2\int_\rho^\infty|u||\partial_\rho u|\rho'd\rho'\ls\n u\n{\nabla u}$. The second bound is Bernstein's inequality. For (ii), remove the longitudinal group by unitarity in $z$. Plancherel's theorem in $t$ reduces the claim to the bound
\[
\int_{|y|\le2R}\Big|\int_{\Sph}G(\omega)e^{i\kappa y\cdot\omega}d\omega\Big|^2dy\ls\frac R\kappa\n G_{L^2(\Sph)}^2,
\]
integrated over $\kappa\in[\lambda,2\lambda)$. After rescaling this is the classical estimate of Agmon and H\"ormander \cite{AH}. Part (iii) is Tao's estimate $\n{e^{it\Delta}\phi}_{L^2_tL^\infty_\rho L^2_\alpha}\ls\n\phi$ on $\R^2$ \cite{Tao}, applied for each $z$ and integrated in $z$. For a single mode the $L^2_\alpha$ norm is a multiple of the modulus. For general $H$ the estimate fails with $L^\infty_\alpha$ in place of $L^2_\alpha$ \cite{Tao}, which is one reason why we decompose into modes.
\end{proof}

\subsection{A localized endpoint estimate}
Part (iii) of Lemma~\ref{trans} has no room. We gain room by localizing both the frequency and the radius. This also works for waves that propagate in $z$, as long as their longitudinal frequency width $\mu$ is small. The dependence on the mode is crude, but that will not matter.

\begin{lemma}\label{loc}
Let $R\lambda\ge1$ and let $m\in\Z$. If $k$ has mode $m$, is supported in $\lambda\le|\xi|<2\lambda$, and its longitudinal frequencies lie in an interval of length $\mu$, then
\begin{equation}\label{locU}
\n{U_k}_{L^2_{t,z}L^\infty_{\rho\sim R}}\ls\jb m\big[(R\lambda)^{-1/4}+(\mu/\lambda)^{1/2}\big]\n k .
\end{equation}
If $H$ has mode $m$ and is supported in $\lambda\le|x_\pe|<2\lambda$, then
\begin{equation}\label{locV}
\n{V_H}_{L^2_{t,z}L^\infty_{\rho\sim R}}\ls\jb m(R\lambda)^{-1/4}\n H .
\end{equation}
\end{lemma}
\begin{proof}
By scaling take $\lambda=1$, so $R\ge1$. It suffices to bound $k\mapsto U_k(t,\rho(t,z),z)$ from $L^2$ to $L^2_{t,z}$ for a measurable function $\rho(t,z)\in[R,2R)$, uniformly in the choice of $\rho(\cdot)$. We insert smooth cutoffs that equal one on the frequency support and compose the operator with its adjoint. The kernel is a product of a transverse and a longitudinal factor. With $\tau=t-t'$ they are, up to constants,
\[
K^\pe_\tau(\rho,\rho')=\int\chi(\kappa)J_m(\rho\kappa)J_m(\rho'\kappa)e^{-i\tau\kappa^2/(2p)}\kappa\,d\kappa,\qquad
K^\parallel_\tau(z)=\int\psi\Big(\frac{r-r_0}\mu\Big)e^{i(zr+h\tau r^2/2)}dr ,
\]
where $\chi\in C_c^\infty((1/2,4))$.

\emph{Longitudinal factor.} A change of $r_0$ only translates $z$ and introduces a phase. After rescaling, $\mu$ becomes $1$ and $\tau$ becomes $\mu^2\tau$. If $\mu^2|\tau|\ge1$, the rescaled kernel is $O((\mu^2|\tau|)^{-1/2})$ on an interval of length $O(\mu^2|\tau|)$ and decays rapidly outside, so in all cases
\begin{equation}\label{Klong}
\n{K^\parallel_\tau}_{L^1_z}\ls1+\mu|\tau|^{1/2}.
\end{equation}

\emph{Transverse factor, all modes.} $K^\pe_\tau(\rho,\rho')$ is, up to a constant, the average of $e^{im\alpha}\mathcal K_\tau(y-y')$ over the angle $\alpha$ between $y$ and $y'$, where $|y|=\rho$, $|y'|=\rho'$ and $\mathcal K_\tau$ is the kernel of the Schr\"odinger group on $\R^2$ with the smooth frequency cutoff $\chi(|\xi|)$. Since $|y-y'|\le4R$, the dispersive estimate and nonstationary phase give, uniformly in $m$,
\begin{equation}\label{Kall}
|K^\pe_\tau|\ls(1+|\tau|)^{-1},\qquad |K^\pe_\tau|\le C_N|\tau|^{-N}\quad(|\tau|\ge C_1R).
\end{equation}

\emph{Transverse factor, large radius.} Suppose $R\ge4\jb m^2$. We claim that
\begin{equation}\label{Kbig}
|K^\pe_\tau|\ls R^{-1}(1+|\tau|)^{-1/2}
\end{equation}
uniformly in $m$. We may take $m\ge0$. Hankel's integral for $H^{(1)}_m$ gives $J_m(x)=x^{-1/2}\Rea[e^{ix}a_m(x)]$ with
\[
a_m(x)=\frac{c_m}{\Gamma(m+\frac12)}\int_0^\infty e^{-u}u^{m-1/2}\Big(1+\frac{iu}{2x}\Big)^{m-1/2}du,\qquad |c_m|=\sqrt{2/\pi}.
\]
In $K^\pe_\tau$ the argument satisfies $x\ge R/2\ge2\jb m^2$. For $m\ge1$ this gives $|1+iu/(2x)|^{m-1/2}\le e^{mu/(2x)}\le e^{u/(4m)}$, and applying $x\partial_x$ to the integrand produces an additional factor $O(u/m)$. The resulting Gamma integrals are bounded uniformly in $m$, so $|a_m|+|xa_m'|\ls1$. For $m=0$ the same bounds are immediate. Hence $K^\pe_\tau$ is a sum of four integrals
\[
(\rho\rho')^{-1/2}\int e^{i(\pm\rho\pm\rho')\kappa-i\tau\kappa^2/(2p)}b(\kappa)\,d\kappa
\]
in which $b$ has compact support and uniformly bounded variation. The second derivative of the phase is $-\tau/p$, and van der Corput's lemma gives \eqref{Kbig}.

\emph{Conclusion.} By Schur's test the square of the operator norm is at most a constant times
\[
S=\int_0^\infty\sup_{\rho,\rho'\in[R,2R)}|K^\pe_\tau(\rho,\rho')|\,(1+\mu\tau^{1/2})\,d\tau .
\]
If $R\ge4\jb m^2$, we use \eqref{Kbig} for $\tau\le C_1R$ and \eqref{Kall} beyond, and find $S\ls R^{-1/2}+\mu$. If $R<4\jb m^2$, then \eqref{Kall} alone gives
\[
S\ls\log(2+R)+\mu R^{1/2}\ls R^{1/2}\big(R^{-1/2}\log(2+R)+\mu\big)\ls\jb m^2\big(R^{-1/2}+\mu\big),
\]
where the last step uses $\log(2+R)\ls R^{1/2}$ and $R\ls\jb m^2$. Taking square roots proves \eqref{locU}. For \eqref{locV} there is no longitudinal factor, and the same argument applies for each $z$ with $\mu=0$ and $2p$ in place of $p$.
\end{proof}

\section{The trilinear estimate}
\begin{proposition}\label{tri}
Let $K>0$ and $0<\theta\le1/2$. Let $g,k$ be functions of modes $m,l$, and assume one of the following.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $g$ is supported in $K\le|r|\le2K$ and $k$ in $|s|\le K/2$, or conversely.
\item The longitudinal frequencies of $g$ and $k$ lie in $K/2\le|r|\le2K$.
\end{enumerate}
Then for every $H\in L^2(\R^3)$ of mode $m+l$
\begin{equation}\label{trieq}
\int_\R|\langle F_{g,k}(t),H\rangle|\,dt\le C_\theta\,(\jb m\jb l)^\theta K^{-1/2}\n g\n k\n H .
\end{equation}
\end{proposition}

Case (a) is immediate, even with $\theta=0$. By \eqref{dual} and the Cauchy--Schwarz inequality in $y$, the left side is at most
\[
C\int\n{U_g(t,\cdot,z)}_{L^2_y}\n{U_k(t,\cdot,z)}_{L^2_y}\sup_y|V_H(t,y,z)|\,dt\,dz ,
\]
and we apply the Cauchy--Schwarz inequality in $(t,z)$, Lemma~\ref{long}(ii) with $d=K/2$, and Lemma~\ref{trans}(iii).

The rest of this section treats case (b). We first let $g,k$ be supported in the transverse annuli $[\gamma,2\gamma)$ and $[\lambda,2\lambda)$ with $\gamma\le\lambda$; the other order is symmetric. Then $F_{g,k}$ is supported in $|x_\pe|\le4\lambda$, so we may restrict $H$ to this region. Normalize $\n g=\n k=\n H=1$, put $D=\jb m\jb l$, so that $\jb{m+l}\ls D$, and for $R\ge1/\lambda$ let
\[
L=R\lambda\ge1,\qquad I_R=\int_{\R^2_{t,z}}\int_{\rho\sim R}|U_gU_kV_H|\,\rho\,d\rho\,dt\,dz .
\]
We need decay of $I_R$ in both $L$ and $\lambda/\gamma$. The next two lemmas give decay in $L$. The first is useful for $\lambda\ll K$ and the second for $\lambda\gtrsim K$.

\begin{lemma}\label{I1}
$I_R\ls D\,K^{-1/2}\big[L^{-1/4}+(\lambda/K)^{1/2}\big]$.
\end{lemma}
\begin{proof}
By density and Fatou's lemma we may assume that $g,k,H$ are smooth with bounded frequency support. For fixed $z$, the Cauchy--Schwarz inequality in $(t,\rho)$ and Lemma~\ref{long}(i) for $U_g$ give
\[
I_R\ls K^{-1/2}\int W(z)\,dz,\qquad W(z)^2=\int_\R\int_{\rho\sim R}|U_k\overline{V_H}|^2\rho\,d\rho\,dt .
\]
Split $k=\sum_{j,\pm}k_{j,\pm}$ according to the sign of $s$ and the interval $[j\lambda^2,(j+1)\lambda^2)$ that contains $hs^2/2$. For fixed $y$ and $z$ the time frequencies of $U_{k_{j,\pm}}\overline{V_H}$ are
\[
\frac{hs^2}2-\frac{|\eta|^2}{2p}+\frac{|x_\pe|^2}{4p}\in\big[(j-C)\lambda^2,(j+C)\lambda^2\big],
\]
since $|\eta|\le2\lambda$ and $|x_\pe|\le4\lambda$. These intervals overlap boundedly often, so Plancherel's theorem in $t$ gives
\[
W(z)^2\ls\sum_{j,\pm}\int_\R\int_{\rho\sim R}|U_{k_{j,\pm}}|^2|V_H|^2\rho\,d\rho\,dt
\ls v_H(z)^2\sum_{j,\pm}\int_\R\sup_{\rho\sim R}|U_{k_{j,\pm}}(t,\rho,z)|^2dt .
\]
Only here, after the orthogonality has been used, do we take the supremum in $\rho$. The Cauchy--Schwarz inequality in $z$ yields
\[
\int W(z)\,dz\ls\Big(\sum_{j,\pm}\n{U_{k_{j,\pm}}}^2_{L^2_{t,z}L^\infty_{\rho\sim R}}\Big)^{1/2}.
\]
Since $|s|\ge K/2$, the longitudinal frequencies of $k_{j,\pm}$ lie in an interval of length $\mu\ls\lambda^2/K$. By \eqref{locU} each term is at most $CD^2[L^{-1/4}+(\lambda/K)^{1/2}]^2\n{k_{j,\pm}}^2$, and we sum.
\end{proof}

\begin{lemma}\label{I2}
$I_R\ls D\,K^{-1/2}\big[1+(K/\lambda)^{1/4}\big]L^{-1/16}$.
\end{lemma}
\begin{proof}
Here we compare the two longitudinal frequencies directly. Let $\nu_0=\lambda L^{-1/2}$ and split $V_H=\Vlow+\Vhigh$ according to whether $|x_\pe|\le\nu_0$ or not.

\emph{Low part.} By Lemma~\ref{trans}(i), $|\Vlow|\ls(\nu_0/R)^{1/2}v_H(z)$ on $\rho\sim R$. With Lemma~\ref{long}(i) for $U_g$ and Lemma~\ref{trans}(ii) for $U_k$, the contribution is
\[
\ls K^{-1/2}(\nu_0/R)^{1/2}(R/\lambda)^{1/2}=K^{-1/2}L^{-1/4}.
\]

\emph{High part.} Summing \eqref{locV} over dyadic annuli $\nu_0\ls\nu\ls\lambda$, where $R\nu\gtrsim R\nu_0=L^{1/2}\ge1$, we get
\begin{equation}\label{Vh}
\n{\Vhigh}_{L^2_{t,z}L^\infty_{\rho\sim R}}\ls D(R\nu_0)^{-1/4}=DL^{-1/8}.
\end{equation}
Let $\mu=(K\lambda)^{1/2}L^{-1/8}$ and cut both longitudinal frequency ranges into dyadic intervals of length comparable to $\mu$. For pairs of equal or adjacent intervals use Lemma~\ref{long}(i) for $U_g$, \eqref{locU} for $U_k$, and $v_H(z)$ for $\Vhigh$. If $\mu$ is larger than a multiple of $K$, only such pairs occur. Each interval has at most three partners, so the sum of these terms is
\[
\ls DK^{-1/2}\big[L^{-1/4}+(\mu/\lambda)^{1/2}\big]=DK^{-1/2}\big[L^{-1/4}+(K/\lambda)^{1/4}L^{-1/16}\big].
\]
The remaining pairs are arranged by a Whitney decomposition into pairs of dyadic intervals of length $d=2^i\mu$ at distance comparable to $d$, where each interval again has boundedly many partners. For each pair use Lemma~\ref{long}(ii) and \eqref{Vh}. Summing first over pairs and then over $d\ge\mu$ gives
\[
\ls D\mu^{-1/2}L^{-1/8}=DK^{-1/2}(K/\lambda)^{1/4}L^{-1/16}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{tri}, case \textup{(b)}]
Let $w=\lambda/K$. For $w\ge1$ Lemma~\ref{I2} gives $K^{1/2}I_R\ls DL^{-1/16}$. For $w\le1$ the two lemmas give, apart from the harmless term $L^{-1/4}$,
\[
K^{1/2}I_R\ls D\min\big(w^{1/2},w^{-1/4}L^{-1/16}\big)\le D(w^{1/2})^{1/3}(w^{-1/4}L^{-1/16})^{2/3}=DL^{-1/24}.
\]
In all cases, therefore,
\begin{equation}\label{gain}
I_R\ls D\,K^{-1/2}L^{-1/24}.
\end{equation}
Next we use that $g$ has the lower transverse frequency. On $\rho\sim R$ Lemma~\ref{trans}(i) gives $|U_g|\ls(\gamma/R)^{1/2}\n{U_g(t,\cdot,z)}_{L^2_y}$. Arguing as for the low part in Lemma~\ref{I2}, we find
\begin{equation}\label{noloss}
I_R\ls K^{-1/2}(\gamma/R)^{1/2}(R/\lambda)^{1/2}=K^{-1/2}(\gamma/\lambda)^{1/2},
\end{equation}
without any loss in the mode. The weighted geometric mean of \eqref{gain} and \eqref{noloss} with weights $\theta$ and $1-\theta\ge1/2$ is
\[
I_R\ls D^\theta K^{-1/2}L^{-\theta/24}(\gamma/\lambda)^{1/4},
\]
which can be summed over dyadic $R\ge1/\lambda$. On the inner disc $\rho<1/\lambda$ we use $|U_g|\ls\gamma\n{U_g(t,\cdot,z)}_{L^2_y}$ and Lemma~\ref{trans}(ii) with $R\sim1/\lambda$, and obtain $K^{-1/2}\gamma/\lambda$. Altogether, for $g,k$ supported in the two annuli,
\[
\int_\R|\langle F_{g,k}(t),H\rangle|\,dt\le C_\theta D^\theta K^{-1/2}(\gamma/\lambda)^{1/4}\n g\n k\n H .
\]
For general $g,k$ we decompose into dyadic annuli. The matrix $\min(\gamma/\lambda,\lambda/\gamma)^{1/4}$ is bounded on $\ell^2$ by Schur's test, so the sum is bounded by the right side of \eqref{trieq}. The passage from finite to infinite sums is justified on bounded time intervals by \eqref{str}, and then the interval is enlarged.
\end{proof}

We now sum over the angular modes.

\begin{proposition}\label{ang}
Let $\sigma>1/4$. If $g,k$ satisfy \textup{(a)} or \textup{(b)} of Proposition~\ref{tri}, but are not necessarily functions of a single mode, then
\[
\int_\R|\langle F_{g,k}(t),H\rangle|\,dt\le C_\sigma K^{-1/2}\n g_\sigma\n k_\sigma\n H .
\]
\end{proposition}
\begin{proof}
We may assume $\sigma\le3/4$. Take $\theta=\sigma-1/4$, and let $g^{(m)},k^{(l)},H^{(n)}$ denote the components of the given modes. By Proposition~\ref{tri} the left side is at most
\[
C_\sigma K^{-1/2}\sum_{m,l}a_mb_lh_{m+l},\qquad a_m=\jb m^\theta\n{g^{(m)}},\quad b_l=\jb l^\theta\n{k^{(l)}},\quad h_n=\n{H^{(n)}} .
\]
Let $a,b,\mathsf h$ be the functions on $\Sph$ with these Fourier coefficients. The sum is a multiple of $\int_{\Sph}a\,b\,\overline{\mathsf h}$. By H\"older's inequality and the embedding $H^{1/4}(\Sph)\subset L^4(\Sph)$ it is at most
\[
C\n a_{H^{1/4}}\n b_{H^{1/4}}\n{\mathsf h}_{L^2}=C\n g_\sigma\n k_\sigma\n H .
\]
If $g$ or $k$ has infinitely many modes, the limit is taken on bounded time intervals as before.
\end{proof}

\begin{remark}
We do not claim that $1/4$ is sharp. The condition comes from summing over the modes with absolute values. For such a sum it cannot be relaxed below $1/4$: if $a,b,\mathsf h$ are $L^2$-normalized indicator functions of an arc of length $\e$, then $\int ab\mathsf h=\e^{-1/2}$, while $\n a_{H^\sigma}\n b_{H^\sigma}\sim\e^{-2\sigma}$ for $\sigma<1/2$. An argument that treats blocks of modes together may well allow smaller $\sigma$.
\end{remark}

We close this section by showing that the third wave cannot be dispensed with.

\begin{proposition}\label{fail}
Let $K>0$. There is no constant $C$ such that $\n{U_gU_k}_{L^1_tL^2_{y,z}}\le C\n g\n k$ for all radial $g,k$ with longitudinal frequencies in $K/2\le|r|\le2K$.
\end{proposition}
\begin{proof}
We use functions supported near the cone on which the phase of $U_g$ vanishes. Let $c=(hp)^{-1/2}$, let $\chi\ge0$ be a nontrivial smooth bump function supported in a compact subset of $(K/(2c),2K/c)$ and $\psi\ge0$ a smooth bump function with $\int\psi=1$. For small $\delta>0$ set
\[
g(\xi,r)=\delta^{-1/2}\chi(|\xi|)\,\psi\big((r-c|\xi|)/\delta\big),\qquad \n g\sim1 .
\]
Since $hc^2=1/p$, the substitution $r=c|\xi|+\delta s$ gives
\[
U_g(t,y,z)=\delta^{1/2}\int\chi(|\xi|)\,e^{i(y\cdot\xi+cz|\xi|)}\,A(|\xi|)\,d\xi,\qquad
A(\kappa)=\int\psi(s)\,e^{i\delta zs+it(hc\kappa\delta s+h\delta^2s^2/2)}ds .
\]
For $|t|,|z|\le\e_0/\delta$ the function $A-1$ and its derivatives are $O(\e_0)$ on $\supp\chi$. Now let $z<0$ and $|\rho-c|z||\le c_1$ with $\rho$ large. The asymptotic expansion of $J_0(\rho\kappa)$ contains the phases $e^{\pm i\rho\kappa}$. One of them combines with $e^{-ic|z|\kappa}$ to a phase that is $O(c_1)$ on $\supp\chi$, and the other gives a rapidly decaying contribution. If $c_1,\e_0$ are small, $c_2$ is small compared with $c\,\e_0$ and $C$ is large, all depending only on $p,h,K,\chi,\psi$, it follows that
\[
|U_g(t,y,z)|\gtrsim\delta^{1/2}\rho^{-1/2}\qquad\text{for }C\le\rho\le c_2/\delta,\ \ |\rho-c|z||\le c_1,\ \ |t|\le\e_0/\delta .
\]
Hence $\n{U_g(t)^2}^2\gtrsim\delta^2\int_C^{c_2/\delta}\rho^{-2}\rho\,d\rho\sim\delta^2\log(1/\delta)$ for these $t$, and $\n{U_g^2}_{L^1_tL^2}\gtrsim(\log(1/\delta))^{1/2}$, which is unbounded.
\end{proof}

\section{Feedback and the proof of the bound}\label{fb}
Recall that $\beta=1$. Let $\sigma>1/4$, $E=\n f_\sigma\ge\n f$ and assume $E>0$. For $M>0$ put $f_{\rm low}=\one_{|r|\le M}f$ and $G=F_{f_{\rm low},f_{\rm low}}$.

\begin{lemma}[High longitudinal frequencies]\label{high}
For every bounded interval $I$ and every measurable $\mathsf m$ with $|\mathsf m|\le1$,
\[
\Big\|\int_I\mathsf m(t)\,(F_{f,f}-G)(t)\,dt\Big\|\le C_\sigma M^{-1/2}E^2 .
\]
\end{lemma}
\begin{proof}
For $K=2^jM$, $j\ge0$, let $f_K=\one_{K<|r|\le2K}f$. Decomposing according to the dyadic interval that contains $\max(|r|,|s|)$ we have
\[
F_{f,f}-G=\sum_K\big(F_{f_K,\one_{|s|\le2K}f}+F_{\one_{|r|\le K}f,f_K}\big).
\]
In each term split the partner of $f_K$ into the parts with longitudinal frequency above and below $K/2$, and use Proposition~\ref{ang} in cases (b) and (a), respectively. By duality with unit vectors $H$ each term contributes $O(K^{-1/2}E^2)$, and we sum over $K\ge M$. Convergence in $K$ follows from \eqref{str}.
\end{proof}

This lemma has nothing to do with $\theta$. For the low frequencies there is no such absolute estimate, by Theorem~\ref{nofb}, and the feedback has to be used. The time frequency of $G$ is at most $hM^2$. We link $M$ to a threshold $a$ for $\n B$ by
\begin{equation}\label{aM}
a=2h^{1/2}M,\qquad\text{that is,}\qquad hM^2=\tfrac14a^2 .
\end{equation}

\begin{lemma}[Low longitudinal frequencies]\label{low}
Let $I$ be a bounded interval on which $\n{B(t)}\ge a$. Then
\[
\Big\|\int_Ie^{-i\theta(t)}G(t)\,dt\Big\|\ls a^{-1/2}\n f^2+a^{-2}\n f^4 .
\]
\end{lemma}
\begin{proof}
On $I$ the phase velocity $v(t):=\theta'(t)=\n{B(t)}^2$ is at least $a^2$, while the frequency of $G$ is at most $a^2/4$. Hence there is no resonance and we can integrate by parts along the trajectory. Since $v$ varies with time, we do this with a multiplier that depends on $v$. Take $\chi$ smooth with $\chi=1$ on $(-\infty,1/4]$ and $\chi=0$ on $[1/2,\infty)$, and set
\[
w_v(q)=\frac{\chi(q/a^2)}{i(q-v)},\qquad v\ge a^2 .
\]
Let $w_v(D_t)$ be the corresponding Fourier multiplier in time. As $\chi(D_t/a^2)G=G$, we have for almost every $t$
\begin{equation}\label{ibp}
\frac d{dt}\Big[e^{-i\theta}\big(w_{v(t)}(D_t)G\big)(t)\Big]=e^{-i\theta}G(t)+e^{-i\theta}v'(t)\big(\partial_vw_{v(t)}(D_t)G\big)(t).
\end{equation}
To justify this, note that $v$ is absolutely continuous. Replace $G$ by $\psi(D_t/N)G$ with a cutoff $\psi$, for which the identity is elementary, integrate over $I$ and let $N\to\infty$. The estimates below apply to the differences.

\emph{Boundary terms.} On the support of $w_v$ we have $|q-v|\gtrsim a^2+|q|$, so $\n{w_v}_{L^{4/3}}\ls a^{-1/2}$. By the Hausdorff--Young inequality the kernel of $w_v(D_t)$ has $L^4$ norm $O(a^{-1/2})$, and with \eqref{str} the boundary terms are $O(a^{-1/2}\n f^2)$.

\emph{Remainder.} We have $|v'|=2|\Rea\langle B,B'\rangle|\le2v^{1/2}\n{F_{f,f}(t)}$. We put the factor $v^{1/2}$ into the multiplier:
\[
v^{1/2}\partial_vw_v(q)=\frac{v^{1/2}\chi(q/a^2)}{i(q-v)^2}.
\]
With $q=a^2q'$, $v=a^2v'$, $v'\ge1$, this is $a^{-3}$ times a function whose $L^1_{q'}$ norm, together with that of its second derivative, is bounded uniformly in $v'$. Its kernel is therefore bounded by $Ca^{-1}(1+a^2|t|)^{-2}$. This bound does not depend on $v$, so we may put $v=v(t)$. Its $L^2$ norm is $O(a^{-2})$. By Young's inequality ($L^{4/3}*L^2\subset L^4$) and H\"older's inequality, the integral of the last term in \eqref{ibp} is
\[
\ls\n{F_{f,f}}_{L^{4/3}_tL^2}\,a^{-2}\,\n G_{L^{4/3}_tL^2}\ls a^{-2}\n f^4 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of \eqref{bound}]
Let $t>0$ and $\n{B(t)}>a$. Since $B$ is continuous and $B(0)=0$, there is a last time $t_0<t$ with $\n{B(t_0)}=a$, and $\n B\ge a$ on $[t_0,t]$. Lemma~\ref{high} with $\mathsf m=e^{-i\theta}$ and Lemma~\ref{low} give
\[
\n{B(t)}\le a+\Big\|\int_{t_0}^te^{-i\theta}F_{f,f}\,dt'\Big\|\le a+C\big(M^{-1/2}E^2+a^{-1/2}E^2+a^{-2}E^4\big).
\]
By \eqref{aM}, $a$ and $M$ are comparable. With $M=E^{4/3}$ every term on the right is $O(E^{4/3})$. For $t<0$ argue in the same way with the time in $(t,0)$ closest to $t$ at which $\n B=a$. The case of general $\beta$ follows by the reduction to $\beta=1$ in Section~1.1.
\end{proof}

\section{Convergence as \texorpdfstring{$t\to\pm\infty$}{t to infinity}}
\begin{proof}[Proof of convergence in Theorem~\ref{main}]
We treat $t\to+\infty$. Fix $a>0$, define $M$ by \eqref{aM}, and let $Q=F_{f,f}-G$. We first show that the increments of $B$ over intervals far out on which $\n B\ge a$ are small.

\emph{High frequencies.} Let $I_1,\dots,I_J$ be disjoint bounded intervals and $|\mathsf m_j|\le1$. We apply Lemma~\ref{high} with $\mathsf m=\sum_j\epsilon_j\one_{I_j}\mathsf m_j$ and average over independent random signs $\epsilon_j$. This gives
\[
\sum_j\Big\|\int_{I_j}\mathsf m_jQ\,dt\Big\|^2=\mathbb E\Big\|\sum_j\epsilon_j\int_{I_j}\mathsf m_jQ\,dt\Big\|^2\ls M^{-1}E^4 .
\]
Hence the supremum of $\n{\int_I\mathsf mQ}$ over bounded intervals $I\subset[T,\infty)$ and $|\mathsf m|\le1$ tends to zero as $T\to\infty$. Otherwise we could choose infinitely many disjoint intervals whose contributions are bounded below.

\emph{Low frequencies.} We return to \eqref{ibp} on an interval in $[T,\infty)$ on which $\n B\ge a$. The remainder is dominated by the function
\[
C\n{F_{f,f}(t)}\,\big[a^{-1}(1+a^2|\cdot|)^{-2}*\n G\big](t),
\]
which is integrable on $\R$ and does not depend on the interval. For the boundary terms let $\mathcal K_v$ be the kernel of $w_v(D_t)$. It satisfies $\n{\mathcal K_v}_{L^4}\ls a^{-1/2}$, and $|\mathcal K_v(t)|\ls(a^2|t|)^{-1}$ because $\n{\partial_qw_v}_{L^1}\ls a^{-2}$, both uniformly in $v\ge a^2$. For $|t|>2S$ this gives
\[
\sup_{v\ge a^2}\n{(\mathcal K_v*G)(t)}\ls a^{-1/2}\n{\one_{|s|>S}G}_{L^{4/3}_tL^2}+(a^2|t|)^{-1}\n{\one_{|s|\le S}G}_{L^1_tL^2},
\]
which tends to zero as $|t|\to\infty$, by choosing first $S$ and then $|t|$ large.

\emph{Conclusion.} There is $d_a(T)\to0$ as $T\to\infty$ such that the increment of $B$ over any bounded interval in $[T,\infty)$ on which $\n B\ge a$ has norm at most $d_a(T)$. Let $T\le t_1<t_2$. If $\n B>a$ on $[t_1,t_2]$, then $\n{B(t_2)-B(t_1)}\le d_a(T)$. Otherwise let $s_1\le s_2$ be the first and last times in $[t_1,t_2]$ with $\n B\le a$. The increments over $[t_1,s_1]$ and $[s_2,t_2]$ are at most $d_a(T)$, and $\n{B(s_2)-B(s_1)}\le2a$. Therefore
\[
\sup_{t_2>t_1\ge T}\n{B(t_2)-B(t_1)}\le2d_a(T)+2a .
\]
Letting $T\to\infty$ and then $a\downarrow0$ we see that $B$ is Cauchy. For $t\to-\infty$ the proof is the same.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{neg}]
Again let $\beta=1$, and assume $f\ne0$. The bound \eqref{str} holds for $h<0$ as well. The time frequency of the whole source $F_{f,f}$ is $h(r^2+s^2)/2-|\xi-\eta|^2/(4p)\le0$, so in Lemma~\ref{low} we may take any $a>0$ and replace $G$ by $F_{f,f}$; the proof uses only that the time frequency is at most $a^2/4$, and the relation \eqref{aM} is not needed. With $a=\n f^{4/3}$ this gives $\n{B(t)}\le a+C(a^{-1/2}\n f^2+a^{-2}\n f^4)\ls\n f^{4/3}$ as in the proof of \eqref{bound}. For the convergence repeat the argument above for each $a>0$ with $Q=0$ and $G=F_{f,f}$.
\end{proof}

The next statement shows that the rate of convergence cannot be controlled by $\n f_\sigma$ alone.

\begin{proposition}\label{norate}
Let $h>0$ and $E>0$, and for radial $f$ let $B_f$ be the solution of \eqref{eq} and $B_{f,\pm}$ its limits. Then, for either sign,
\[
\liminf_{T\to\infty}\ \sup_{f\ \mathrm{radial},\,\n f=E}\ \sup_{\pm t\ge T}\n{B_f(t)-B_{f,\pm}}>0 .
\]
\end{proposition}
\begin{proof}
Fix a nonnegative radial bump function $f$ with $\n f=E$, and let $f_S=e^{-iS(hr^2/2-|\xi|^2/(2p))}f$ for $S\in\R$. By the identity preceding \eqref{dual},
\[
F_{f_S,f_S}(S+s,x)=e^{iS|x_\pe|^2/(4p)}F_{f,f}(s,x).
\]
Let $A_0=\n{F_{f,f}(0)}>0$. By Theorem~\ref{main} the derivatives $\theta_S'$ of the corresponding phases are bounded uniformly in $S$. As $F_{f,f}$ is continuous, there is $\delta>0$ independent of $S$ such that for $0\le s\le\delta$ we have $\n{F_{f,f}(s)-F_{f,f}(0)}\le A_0/4$ and $|\theta_S(S+s)-\theta_S(S)|\le1/4$. Removing the fixed unimodular factors we get
\[
\n{B_{f_S}(S+\delta)-B_{f_S}(S)}\ge\delta A_0/2 .
\]
So at one of these two times the distance to the limit is at least $\delta A_0/4$. Let $S\to\pm\infty$.
\end{proof}

\appendix
\section{Formal origin of the equation}\label{app}
We indicate how \eqref{eq} arises from the three-field system of \cite{HeI,HeII}. This is a formal derivation. We separate what is a computation from what is assumed, and nothing here is used in the proofs above.

In the system, two waves $u,v$ with different speeds are coupled through a third field $\phi$. In suitable units and to leading order, $\phi$ is driven by a spatially homogeneous background $X=Z(\tau)$, where $Z$ is $\pi$-antiperiodic, and a Fourier mode of $\phi$ with wave number $\rho$ solves Hill's equation $a''+(\rho^2+Z^2)a=0$. Let $\nu(\rho)$ be its characteristic exponent in a stability interval. The square of $\phi$, multiplied by the background, radiates into the wave $u$. Two inputs with wave vectors $k,l$ produce an output with wave vector $k+l$ and detuning
\[
\mathcal D(k,l)=|k+l|+1-\nu(|k|)-\nu(|l|).
\]
The interaction is resonant near a wave number $p$ with
\[
\nu(p)=p+\tfrac12,\qquad\nu'(p)=1,\qquad h:=-\nu''(p)\ne0 ,
\]
and the existence of such $p$ is an assumption here. Take $k=pe_3+\delta(\xi,r)$ and $l=pe_3+\delta(\eta,s)$ with small $\delta$. Taylor expansion gives
\begin{align*}
|k+l|&=2p+\delta(r+s)+\delta^2\frac{|\xi+\eta|^2}{4p}+O(\delta^3),\\
\nu(|k|)&=p+\tfrac12+\delta r+\delta^2\Big(\frac{|\xi|^2}{2p}-\frac{hr^2}2\Big)+O(\delta^3).
\end{align*}
The matching conditions cancel the terms of order $1$ and $\delta$, and
\[
\mathcal D(k,l)=\delta^2\Big[\frac h2(r^2+s^2)-\frac{|\xi-\eta|^2}{4p}\Big]+O(\delta^3).
\]
With the slow time $t=\delta^2\tau$ this is the phase in \eqref{source}. No symmetry of the inputs is needed for this computation.

The feedback comes from energy conservation: the radiated energy is taken from the background, which changes the shape of $Z$ and hence $\nu$. We \emph{assume} that on the slow time scale the background parameters respond linearly to the radiated energy. The detuning then changes by a multiple of $\n B^2$, and the accumulated phase is $\theta$ with $\theta'=\beta\n B^2$. The sign $\beta>0$ is a further condition on the response of the background.

To turn this into a theorem one would have to prove the linear response law, control the nonresonant terms and the slowly varying Floquet basis, and show that the initial profile of the packets is compatible with the background. We have not done this. The approximation is also made on fixed slow-time windows, and we make no claim about exchanging that limit with $t\to\infty$.

\section*{Declarations}
This paper is part of AVEN, a research project initiated and directed by the author. The mathematics, the text and the programs were produced primarily by large language models, OpenAI ChatGPT and Anthropic Claude. An earlier version in Chinese, prepared with both, contained the result for radial data. For the present version Claude rechecked that proof, added Theorem~\ref{nofb}, the dependence on $\beta$ and the extension to data with angular regularity, and wrote this text. A separate instance of Claude acted as an adversarial checker; this is not peer review. Theorem~\ref{neg} in its present form and Propositions~\ref{smooth} and~\ref{fail} go back to its report. No human has checked the proofs, no specialist has reviewed them, and there is no formal verification. A reader who wants to test the paper should begin with Lemmas~\ref{loc}, \ref{I1} and~\ref{low}.

The script \texttt{anc/radiation\_check.py} tests the uniformity in $m$ of the kernel bounds \eqref{Kall} and \eqref{Kbig} and solves \eqref{eq} for Gaussian data. It is not part of any proof.

The author received no funding for this work and has no competing interests.

\end{document}